\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,mathtools,amssymb}
\usepackage{xcolor}
\definecolor{ink}{RGB}{22,70,103}
\usepackage[colorlinks=true,allcolors=ink,pdfauthor={Yanyi Li},pdftitle={Two Lower-Tail Conjectures Equivalent to Sidorenko's Inequality}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\DeclareMathOperator{\LT}{LT}
\newcommand{\av}[1]{\langle #1\rangle}
\makeatletter
\renewcommand{\@settitle}{\begin{center}\normalfont\normalsize\bfseries\@title\end{center}}
\makeatother
\title[{\protect\fontsize{7}{9}\protect\selectfont Two Lower-Tail Conjectures Equivalent to Sidorenko's Inequality}]{Two Lower-Tail Conjectures Equivalent to Sidorenko's Inequality}
\author{Yanyi Li}
\address[Yanyi Li]{Peking University}
\email{\href{mailto:liyanyi26@stu.pku.edu.cn}{liyanyi26@stu.pku.edu.cn}}
\date{}
\begin{document}
\begin{abstract}
We prove that two conjectures of Yufei Zhao on lower tails in random graphs are each equivalent, graph by graph, to Sidorenko's inequality, and deduce from OpenAI's counterexample that both conjectures are false.
\end{abstract}
\maketitle

\section{Introduction}
For a fixed graph $H$, the large deviation principle of Chatterjee and Varadhan~\cite{CV} gives a variational formula for the lower tail of the number of copies of $H$ in the dense Erd\H{o}s--R\'enyi random graph $G(n,p)$ (see Lubetzky and Zhao~\cite[Theorem~2.7]{LZ}). A constant minimizer corresponds to lowering the edge probability uniformly.

We show that uniform reduction is optimal at every target precisely when $H$ satisfies Sidorenko's inequality. The same characterization holds in the sparse limit.

Fix a finite simple bipartite graph $H$ with $m\ge 1$ edges. For a graphon, that is, a symmetric measurable function $W\colon[0,1]^2\to[0,1]$, write $\av{W}=\int_{[0,1]^2}W$ and
\[
 t(H,W)=\int_{[0,1]^{V(H)}}\prod_{ij\in E(H)}W(x_i,x_j)
                \prod_{i\in V(H)}dx_i .
\]
We say that $H$ has the \emph{Sidorenko property}~\cite{Sid} if
\begin{equation}\label{sid}
 t(H,W)\ge \av{W}^{m}\qquad\text{for every graphon }W.
\end{equation}

For $0<p<1$ put
\[
 I_p(x)=x\log\frac{x}{p}+(1-x)\log\frac{1-x}{1-p},
 \qquad h(x)=x\log x-x+1 ,
\]
with $0\log 0=0$. In the notation of Zhao~\cite{Z}, the dense lower-tail problem and its sparse limit are
\begin{align*}
 \LT_p(H,q)&=\inf\bigl\{\av{I_p(W)}: t(H,W)\le q^m\bigr\}, &&0\le q\le p,\\
 \LT(H,r)&=\inf\bigl\{\av{h(W)}: t(H,W)\le r^m\bigr\}, &&0\le r\le 1.
\end{align*}
Truncating $W$ at $p$ in the first problem increases neither the cost nor the $H$-density. Writing $W=pU$ and using $p^{-1}I_p(px)\to h(x)$ uniformly on $[0,1]$ gives $p^{-1}\LT_p(H,pr)\to\LT(H,r)$ as $p\downarrow0$.

Zhao proposed the following two conjectures for bipartite graphs.

\smallskip
\noindent\textbf{Dense case} (Zhao~\cite[Conjecture~2.3]{Z}).
For every $0<p<1$ and $0\le q\le p$, the constant graphon $W\equiv q$ uniquely minimizes $\LT_p(H,q)$.

\smallskip
\noindent\textbf{Sparse limit} (Zhao~\cite[Conjecture~2.5]{Z}).
For every $0\le r\le1$, the constant graphon $W\equiv r$ uniquely minimizes $\LT(H,r)$.

\smallskip

Lubetzky and Zhao~\cite[proof of Proposition~3.5]{LZ} deduced the dense assertion from~\eqref{sid} by Jensen's inequality. The same argument applies in the sparse limit. Zhao~\cite[\S2.2]{Z} suggested that Conjecture~2.3 might hold even if Sidorenko's conjecture failed.

For the converse, a graphon violating~\eqref{sid} has greater edge density than the constant graphon with the same $H$-density. Scaling both by $s$ preserves this advantage. The $x\log x$ term in both entropy functions then yields a saving of order $s\log(1/s)$, while the cost of inhomogeneity is only of order $s$. The proof gives a uniform bound in $p$ for the relative target $q/p$.

\section{Equivalence with Sidorenko's inequality}

\begin{theorem}\label{thm:equiv}
For $H$ as above, the following statements are equivalent.
\begin{enumerate}
  \item[\textup{(i)}] $H$ satisfies Sidorenko's inequality~\eqref{sid}.
  \item[\textup{(ii)}] Zhao's Conjecture~2.3 holds for $H$.
  \item[\textup{(iii)}] Zhao's Conjecture~2.5 holds for $H$.
\end{enumerate}
Moreover, if \textup{(i)} fails, there exists $\delta>0$ such that for all $0<r<\delta$ and $0<p<1$,
\[
 \LT_p(H,pr)<I_p(pr) \qquad\text{and}\qquad \LT(H,r)<h(r).
\]
\end{theorem}

\begin{proof}
Suppose \eqref{sid} holds. Write $F=I_p$ or $h$, and let $a=p$ or $1$, respectively.
If $t(H,W)\le z^m$ with $0\le z\le a$, then $\av{W}\le z$. Strict convexity of $F$ and strict decrease on $[0,a]$ give
\[
 \av{F(W)}\ge F(\av{W})\ge F(z),
\]
with equality throughout only for $W=z$ almost everywhere. This is the Jensen argument of Lubetzky and Zhao~\cite[proof of Proposition~3.5]{LZ}.

Conversely, choose a graphon $U$ violating~\eqref{sid} and fix
$t(H,U)^{1/m}<\beta<\alpha:=\av U$.
For $0<s<1$, the graphon $sU$ has $H$-density below $(s\beta)^m$ but edge density $s\alpha>s\beta$. To compare costs at this same relative scale for all $p$, put
\[
 F_p(x)=\frac{I_p(px)-I_p(0)}{p}\quad(0<p<1),\qquad F_0(x)=h(x)-1.
\]
For $0\le p<1$ and $0\le x\le1$ we have
\[
 x\log x+x\log(1-p)-x\le F_p(x)\le x\log x+x\log(1-p).
\]
Indeed, for $p>0$ the difference between $F_p(x)$ and the upper bound is
$(1-px)\log(1-px)/p\in[-x,0]$, and for $p=0$ it is $-x$. Since $U\log U\le0$,
\begin{align*}
 \av{F_p(sU)}-F_p(s\beta)
 &\le s\bigl[(\alpha-\beta)\log\bigl(s(1-p)\bigr)+\beta(1-\log\beta)\bigr]\\
 &\le s\bigl[(\alpha-\beta)\log s+\beta(1-\log\beta)\bigr].
\end{align*}
This is strictly negative for $r=s\beta<\delta:=\beta(\beta/e)^{\beta/(\alpha-\beta)}$.
Thus $psU$ has lower cost than $pr$ in the dense problem, as does $sU$ compared with $r$ in the sparse limit.
\end{proof}

\noindent\textit{Remark.} In fact, it suffices that the constant graphon minimize $\LT_p(H,q)$ for a single fixed $p\in(0,1)$ and every $q\in[0,p]$. Uniqueness need not be assumed.

\begin{corollary}
The $35$-vertex, $66$-edge bipartite graph of OpenAI~\cite{OAI} refutes both Conjectures~2.3 and~2.5 of Zhao~\cite{Z}.
\end{corollary}
\begin{proof}
For this incidence graph of $22$ triples on $13$ points, OpenAI~\cite[Theorem~1.1]{OAI} constructed a finite simple graph $G$ with $t(H,G)<t(K_2,G)^{66}$. Partition $[0,1]$ into $N=|V(G)|$ equal intervals and let $W_G$ equal the adjacency matrix of $G$ on the corresponding rectangles. For every graph $F$, the product cells contributing to $t(F,W_G)$ correspond exactly to homomorphisms $F\to G$, each of weight $N^{-|V(F)|}$. Hence $t(F,W_G)=t(F,G)$, so $W_G$ violates~\eqref{sid}. Apply Theorem~\ref{thm:equiv}.
\end{proof}

\end{document}